\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,fancyhdr}
\usepackage[hmargin=29mm,top=27mm,bottom=27mm,headheight=15pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154C61}
\usepackage[unicode,colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
 pdfauthor={Chung Pang Mok and Huimin Zheng},
 pdftitle={A spectral height bound and Fermat's equation over Q(zeta p)},
 pdfsubject={Fermat curves over totally real, CM and cyclotomic fields}]{hyperref}
\pdftrailerid{}
\allowdisplaybreaks[1]
\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=5pt}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\fP}{\mathfrak P}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fa}{\mathfrak a}
\newcommand{\Nrm}{\mathrm N}
\newcommand{\av}{\mathop{\mathrm{av}}\nolimits}
\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\cutoff}{30\,000}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\radf}{rad}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\num}{num}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{criterion}[theorem]{Criterion}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ghroot}{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676}
\newcommand{\src}[2]{\href{\ghroot/lean/OAI/NumberTheory/Beal/#1.lean}{#2}}
\newcommand{\oaipaper}[2]{\href{\ghroot/preprints/#1-December-14-2026/paper.pdf}{\emph{#2}}}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\title{A spectral height bound and Fermat's equation over $\mathbb{Q}(\zeta_p)$}
\author{Chung Pang Mok \and Huimin Zheng}
\date{16 December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries A spectral height bound and\\[4pt] Fermat's equation over $\mathbb Q(\zeta_p)$\par}
    \vspace{11pt}
    {\large\def\and{\qquad}\@author\par}
    \vspace{5pt}
    {\small\@date\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\thispagestyle{opening}
\begin{abstract}
For every odd prime $p$ we prove that $x^p+y^p=z^p$ over $\mathbb{Q}(\zeta_p)$ implies $xyz=0$. More generally, if a finite abelian extension of $\mathbb{Q}$ of degree $d$ and discriminant $\Delta$ is unramified at $3$, a nontrivial solution of exponent $m\ge 2$ satisfies $m<11550+750d^{-1}\log|\Delta|+375\log d$. We derive a height inequality over totally real and CM fields from the spectral inequality in OpenAI's Lean proof of Beal's conjecture. Complex conjugation allows us to choose one coordinate whose finite-place contribution differs from the height of the powered triple by at most twice the original height plus $\log 2$. We apply a degree-six cover to that coordinate. For the remaining odd primes below $30000$ we give a reproducible verification using the criteria of Kolyvagin and Sweeney.
\end{abstract}

\section{Introduction}

Let $\zeta_N$ denote a primitive $N$th root of unity. We consider the
Fermat curve when the exponent and the conductor of the ground field
are the same prime.

\begin{theorem}\label{th:main}
For every odd prime $p$, the equation
\[
             x^p+y^p=z^p,\qquad x,y,z\in\Q(\zeta_p),
\]
implies $xyz=0$. Equivalently, there is no solution in nonzero
elements of $\Z[\zeta_p]$.
\end{theorem}

The equivalence follows by homogeneity. Kummer and Hilbert treated the
regular primes. For irregular primes the classical approach separates
solutions according to divisibility at $1-\zeta_p$.
Kolyvagin developed criteria for both cases
\cite{K95,K99,K01}, and Sweeney \cite{Sw} gave a further criterion
for the second case. In earlier work \cite[Theorems 1 and 2]{MZ}
we obtained an asymptotic statement under a uniform height inequality
and an unconditional finite range $p<163\,577\,356$. The starting
point in that asymptotic argument was unspecified.

We give an explicit bound that overlaps the finite range. For a
number field $K$ write
\[
 d_K=[K:\Q],\qquad D_K=d_K^{-1}\log|\disc(K)|.
\]
We use the absolute logarithmic projective height $h$ with the maximum
norm at every place. A point is called nontrivial if all three
coordinates are nonzero.

\begin{theorem}\label{th:height}
Let $K$ be a totally real field or a CM field. If $m\ge2$ is an
integer and $P=(x:y:z)$ is a nontrivial $K$-point of
$x^m+y^m=z^m$, then
\begin{equation}\label{eq:mainheight}
       (m/75-4)h(P)<D_K+\tfrac12\log d_K+15 .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:abelian}
Let $K/\Q$ be a finite abelian extension unramified at $3$.
A nontrivial point as above requires
\[
              m<11\,550+750D_K+375\log d_K .
\]
In particular, if $K=\Q(\zeta_N)$ and $3\nmid N$, then
$m<11\,550+1125\log N$.
\end{corollary}

\lead{Strategy}
Kolyvagin and Sweeney \cite[Appendix A]{Sw} combine a uniform
$abc$ conjecture with a height lower bound in abelian extensions.
We use a Frobenius lower bound from \cite[\S2]{MZ} and prove
\eqref{eq:mainheight} directly from a spectral inequality.
The latter is an intermediate theorem in the Lean development
of Beal's conjecture \cite{Lean}. We use the cover $D$ of
\cite[\S3]{Beal} to convert approximation at a single point of the
base into approximation to three rational directions.

The choice of that point matters. In the integer and Eisenstein
integer applications of \cite[\S4]{Beal}, the complex conjugates of
each summand have a common modulus. In a CM field the ordering of the
three moduli may change with the embedding. We use $s\bar s$ for a
ratio $s$ of two of the original coordinates to control all the
archimedean contributions to the remaining summand at once.
Its finite contribution is then at least $(m-2)h(P)-\log2$.
The spectral gain from the three directions has leading coefficient
$9/50$, whereas the cost of the point on the cover has coefficient
$1/6$. Their difference is $1/75$.

Related spectral estimates over the rational integers occur in
Hotta's work on Fermat--Catalan equations \cite{Hotta} and in
Roguski's study of the Strong Fermat equation \cite{Rog}. The latter
also uses the three rational directions and the corresponding
hexagonal metric. Here the variables may be arbitrary elements of
the ground field. We account for their common fractional ideal and
for ramification without introducing the degree of a Galois closure
into the final estimate.

\lead{External input}
We use the Lean theorem whose full name in \cite{Lean} is
\begin{center}
\src{SpectralBound/Inequality}{\texttt{OAI.NumberTheory.Beal.Spectral.inequality}}.
\end{center}
Section~\ref{sec:spectral} gives the translation from the Lean definitions,
including the auxiliary matrix and the universal quantifier over
local maps. The distinction between the written and formal proofs of
Beal's conjecture is explained in \cite{Lean}. The module containing
this inequality is among those replayed in \cite{MIT}. The proofs
and computations in the present paper have not been formalized.

\section{A bound at the finite places}\label{sec:cm}

For a place $v$ of a number field $K$ over a place $v_0$ of $\Q$,
use the absolute value extending the standard one and put
$n_v=[K_v:\Q_{v_0}]/d_K$. Write $\nu_v=-\log|\cdot|_v$, with
$\nu_v(0)=+\infty$. Thus
\[
 h(z_0:\cdots:z_r)=\sum_v n_v\log\max_i|z_i|_v,\qquad h(z)=h(1:z).
\]
The local weights over a given place add under extension. At a finite
place $v\mid\ell$ write $\ord_v=\nu_v/\log\ell$, so $\ord_v(\ell)=1$.
We reserve $v_{\fq}$ for the discrete valuation with value $1$ on a
uniformizer at the prime ideal $\fq$.

Let $h=h(x:y:z)$ and $H=mh$. By permuting the three signed terms
of $x^m+y^m-z^m=0$ and moving terms across the equality we may write
\[
 A=B+C,\qquad A=\pm a^m,\quad B=\pm b^m,\quad C=\pm c^m,
 \qquad (a,b,c)\text{ a permutation of }(x,y,z).
\]
For this choice set
\[
 M_v=\max(|A|_v,|B|_v,|C|_v),\qquad
 L_B=\sum_{v\nmid\infty}n_v\log\frac{M_v}{|B|_v}.
\]

\begin{lemma}\label{lem:cm}
If $K$ is totally real or CM and $h>0$, the terms can be ordered so that
\begin{equation}\label{eq:LB}
                   L_B\ge H-2h-\log2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $s\mapsto\bar s$ for the CM involution, or the identity if $K$
is totally real. For every embedding $\sigma$ we have
$\sigma(\bar s)=\overline{\sigma(s)}$.
If the three coordinates have equal modulus at one embedding,
then $|B/C|=|1+B/C|=1$ there, so $B/C$ is a primitive cube root of
unity. Both $A/C$ and $B/C$ are then roots of unity, as are $a/c$
and $b/c$. This gives $h=0$.

Choose $a,c$ with unequal moduli at one embedding. Then
$u=s\bar s\ne1$ for $s=a/c$. In particular $|s|_v^2$ differs from
$1$ at every infinite place. At such a place write $r=|s|_v$.
The reverse triangle inequality and $M_v\le 2\max(|A|_v,|C|_v)$ give
\[
 \frac{|B|_v}{M_v}
 \ge\frac{|r^m-1|}{2\max(1,r^m)}
 \ge\frac{|1-u|_v}{2\max(1,|u|_v)} .
\]
Indeed $1-\min(r,r^{-1})^m\ge1-\min(r,r^{-1})^2$.
The product formula gives
\[
 \sum_v n_v\log\frac{\max(1,|u|_v)}{|1-u|_v}=h(u).
\]
The finite terms are nonnegative and $h(u)\le 2h(s)\le2h$.
Thus the archimedean part of $\sum_v n_v\log(M_v/|B|_v)=H$
is at most $2h+\log 2$.
\end{proof}

Let $\cS$ consist of the primes $\fq$ of $K$ where the valuations of
$a,b,c$ are not all equal. For a finite set $T$ of primes of a field $L$
write $\radf_L(T)=d_L^{-1}\sum_{\fq\in T}\log\Nrm\fq$.
We will use
\begin{equation}\label{eq:rad}
                         \radf_K(\cS)\le 3h .
\end{equation}
Indeed for each $\fq\in\cS$ at least one of the three valuations
exceeds the minimum by at least one. If
$M'_v=\max(|a|_v,|b|_v,|c|_v)$, the sum of
$n_v\log(M'_v/|t|_v)$ over all places and $t=a,b,c$, counted with
multiplicity, equals $3h$ and majorizes the left side.

\section{The spectral input}\label{sec:spectral}

We state the specialization to the band $[1,2)$ of the theorem
\src{SpectralBound/Inequality}{\texttt{Spectral.inequality}} in
\cite{Lean}. The names linked below refer to the fixed revision in
that reference.

\subsection{Local data}

Let $E/\Q$ be a totally imaginary finite Galois extension and
$X\in\OO_E^2$ a nonzero row. At each finite place $v\mid\ell$ fix an
embedding inducing $v$ into $\overline{\Q}_\ell$ and let
$\C_\ell$ be the completion of $\overline{\Q}_\ell$.
A \src{Jets}{\emph{jet}} is a map
$D:\overline{\Q}_\ell\to\C_\ell$ such that for all $u,z$,
\begin{align}
 |D(u+z)-D(u)-D(z)|_\ell&\le\max(|u|_\ell,|z|_\ell),\nonumber\\
 |D(uz)-uD(z)-zD(u)|_\ell&\le |u|_\ell|z|_\ell .\label{eq:jet}
\end{align}
No continuity is required.

Choose rows $\alpha_v,\beta_v$ forming a matrix in
$\mathrm{SL}_2(\Z)$, with $\det(X,\beta_v)\ne0$, and put
\[
             t_v=\frac{\det(\alpha_v,X)}{\det(X,\beta_v)} .
\]
Take real numbers $w_v,c_v\ge0$ and $d_v\le c_v$, all zero outside
a finite set. Require
\begin{equation}\label{eq:fits}
      \nu_v(t_v)\ge c_v,\qquad \nu_v(Dt_v)\ge d_v
                     \quad\text{for every jet }D.
\end{equation}
Here we identify the arguments with their images in
$\overline{\Q}_\ell$. The parameters of \src{Jets}{\texttt{JBound}}
in \src{Spectral}{\texttt{Flag.Fits}} are $c_v/\log\ell$ and
$d_v/\log\ell$. In particular $d_v$ can be negative.
The stability condition is that there be one $\rho>1/2$ such that
\begin{equation}\label{eq:stable}
 \sum_{v\nmid\infty} n_v\frac{w_v}{2}
       \left(1-2\ind_{\det(\alpha_v,Z)=0}\right)\ge\rho
                 \quad\text{for every }0\ne Z\in E^2 .
\end{equation}

\subsection{The matrix and the bound}

Let $L$ be an integral matrix over $\OO_E$ with two columns and
last two rows zero. For each $\tau\in\Gal(E/\Q)$ designate one of
its rows equal to $\tau(X)$. In \src{Spectral}{\texttt{Input}} the
map \texttt{slot} making these choices need not be injective.
Rows other than the designated rows and the last two may be chosen
freely. For each embedding $\sigma:E\hookrightarrow\C$ put
\[
 \Xi_\sigma=\Id+\sigma(L)^*\sigma(L),\qquad
 J=\av_\sigma\tfrac12\log\det\Xi_\sigma,\qquad
 \delta_v=-\log\max_i|X_i|_v .
\]
The star denotes conjugate transpose and the average is uniform over
all complex embeddings. Define
\begin{align*}
 S_v&=\av_\sigma\left(\tfrac14\log\det\Xi_\sigma+
          \tfrac12\log(\alpha_v\Xi_\sigma^{-1}\alpha_v^t)\right),\\
 \psi_v&=\int_1^2\min\{uw_v,\,2c_v-uw_v,\,d_v\}\,\frac{du}{u^2}.
\end{align*}
Both logarithms are real since $\Xi_\sigma$ is positive definite.

\begin{theorem}[OpenAI, {\cite{Lean}}]\label{th:spectral}
For the data above satisfying \eqref{eq:fits} and \eqref{eq:stable},
\begin{equation}\label{eq:spectral}
 \sum_{v\nmid\infty}n_v(\psi_v+\delta_v-w_v S_v)
 \le \tfrac12 J+\log2+2\theta,\qquad
 2\theta=-\gamma-\log(2\pi)+2\log2 ,
\end{equation}
where $\gamma$ is Euler's constant.
\end{theorem}

\noindent
To check the normalization, the \src{Band}{\texttt{Band}} has width
$1-1/2$ and logarithmic length $\log 2$. The measure in
\src{Spectral}{\texttt{Flag.psi}} is the pushforward of Lebesgue
measure by $\exp$, hence $du/u$. Its integrand is the minimum of
$w_v,2c_v/u-w_v,d_v/u$. Moving a further $1/u$ into the measure
gives $\psi_v$ above. The coefficient of $\delta_v$ in
\src{Spectral}{\texttt{Input.Bound}} is twice the width. The right
side is the width times $J+2\log2+4\theta$, with $\theta$ obtained by
substituting $2$ for the ratio of endpoints in
\src{Spectral}{\texttt{theta}}. In particular $\theta<0$.

\section{Approximation to three rational directions}\label{sec:three}

We pass from the matrix in Theorem~\ref{th:spectral} to a projective
height estimate over a possibly nonnormal field. We first control all
jets in terms of the different.

\begin{lemma}\label{lem:jets}
Let $F$ be a number field and $v$ a finite place above $\ell$, with
absolute ramification index $e$ and different exponent $b$, measured
in powers of the maximal ideal. For any embedding inducing $v$, any
jet $D$ and any $t\in F$ integral at $v$,
\begin{equation}\label{eq:diff}
 \ord_v(Dt)\ge-b/e,\qquad
 \ord_v(Dt)\ge\ord_v(t)-(b+1)/e .
\end{equation}
\end{lemma}
\begin{proof}
Let $R$ be the localization of $\OO_F$ at $v$ and let
$\mathcal V=\OO_{\C_\ell}$. By \eqref{eq:jet}, $D(0)=0$ and reduction
of $D$ modulo $\mathcal V$ defines a $\Z$-derivation
$R\to\C_\ell/\mathcal V$ into the indicated $R$-module. Thus it
factors through $\Omega^1_{R/\Z}$.

The different annihilates this module. Indeed base change of
$\Omega^1_{\OO_F/\Z}$ to $\Z_\ell$ and projection to the factor at
$v$ gives the differentials of the completed integer ring over
$\Z_\ell$. The maximal unramified subextension contributes no
differentials. Over its integer ring the extension is generated by
a uniformizer $\pi$ with Eisenstein polynomial $f$. The differential
module is killed by $f'(\pi)$, which generates the different
\cite[Ch.~III]{Serre}. Faithful flatness of completion gives the
annihilation over $R$. Only the module of differentials has been
completed. This proves the first bound.

For $t\ne0$ write $t=\varpi^j u$ with $\varpi$ a uniformizer in $R$
and $u\in R^\times$. Dividing the product estimate in
\eqref{eq:jet} by the absolute value of the product shows that
\[
                 \frac{Dt}{t}\equiv
                 j\,\frac{D\varpi}{\varpi}+\frac{Du}{u}
                      \pmod{\mathcal V}.
\]
The first bound applied to $\varpi,u$ proves the second. For $t=0$
both follow from $D(0)=0$.
\end{proof}

Fix the three rows
\[
              \cA=\{(1,0),(0,1),(1,-1)\}.
\]
If $Y\in F^2$ has direction $P=[Y]$ distinct from these three, define
the local proximity to a row $\alpha\in\cA$ by
\[
 \lambda_v(P,\alpha)=
             \log\frac{\max_i|Y_i|_v}{|\det(\alpha,Y)|_v}.
\]
This is independent of the representative and is nonnegative at
finite places.

\begin{proposition}\label{prop:three}
Let $F$ be totally imaginary, of degree $n$, and let
$P\in\PP^1(F)$ avoid the three directions in $\cA$. At every finite
place choose $\alpha_v\in\cA$ and a real number
$0\le c_v\le\lambda_v(P,\alpha_v)$. Write $T=\{v:c_v>0\}$ and
$C_*=\sum_{v\nmid\infty}n_v c_v$. Then
\begin{equation}\label{eq:three}
 \frac9{25}C_*
 \le h(P)+D_F+\tfrac12\radf_F(T)+\tfrac12\log n+7 .
\end{equation}
\end{proposition}

\begin{proof}
The set $T$ is finite since each determinant is nonzero. Pass to the
Galois closure $E$ of $F$ over $\Q$ and pull the choices up to all
places of $E$ above each place of $F$. We use the same letters for
these data. In particular the weighted sums are unchanged.

\lead{Stability}
For each fixed $\alpha\in\cA$ the product formula applied to
$\det(\alpha,Y)$ gives
\begin{equation}\label{eq:one}
    \sum_{\alpha_v=\alpha,\ v\nmid\infty}n_v c_v
    \le \sum_{v\nmid\infty}n_v\lambda_v(P,\alpha)
    \le h(P)+\log2 .
\end{equation}
Indeed $\lambda_v(P,\alpha)\ge-\log 2$ at infinity.
This use of the determinant to bound concentration follows the
stability argument of \cite[\S2, Local coordinates and weights]{Progressions}.
If $C_*\le2h(P)+2\log2+3/2$, then \eqref{eq:three} holds immediately.
Otherwise take $w_v=2c_v/3$. A nonzero vector can be parallel to at
most one of the three rows. Consequently the left side of
\eqref{eq:stable} is at least
$(C_*-2h(P)-2\log2)/3>1/2$, uniformly in that vector.

\lead{Local data}
Where $c_v>0$, complete $\alpha_v$ to a unimodular basis of
determinant one. On normalizing $Y$ locally to maximum norm one,
$\det(\alpha_v,Y)$ has norm less than one, so $\det(Y,\beta_v)$
has norm one. Where $c_v=0$ we may change the row of weight zero
and take the basis $((1,0),(0,1))$ or $((0,1),(-1,0))$ to put a
coordinate of maximum norm in the denominator. Thus $\nu_v(t_v)\ge c_v$
in either case. The slope is in $F$ and is unchanged by scaling $Y$.
For $v\mid\ell$ let $b_v,e_v$ refer to the place of $F$ below $v$,
and set
\[
    \epsilon_v=\frac{b_v+\ind_{c_v>0}}{e_v}\log\ell,\qquad
    d_v=c_v-\epsilon_v .
\]
For positive $c_v$ use the second inequality of Lemma~\ref{lem:jets},
and for zero $c_v$ use the first. This proves \eqref{eq:fits}, with
\begin{equation}\label{eq:loss}
       \sum_{v\nmid\infty}n_v\epsilon_v=D_F+\radf_F(T)
\end{equation}
by the norm formula for the different. In particular all data of
nonzero weight or nonzero bound have finite support.

\lead{A representative over $F$}
Write $\fa=Y_1\OO_F+Y_2\OO_F$. There exists $0\ne\lambda\in\fa^{-1}$
such that $X=\lambda Y\in\OO_F^2$ satisfies
\begin{equation}\label{eq:rep}
 \max_i|\sigma(X_i)|\le R:=2\exp\bigl(h(P)+D_F/2\bigr)
                   \quad\text{for every }\sigma:F\hookrightarrow\C .
\end{equation}
To see this, put $h_\infty=\av_\sigma\log\max_i|\sigma(Y_i)|$.
Then $h(P)=h_\infty-n^{-1}\log\Nrm\fa$. In the Minkowski embedding
with one coordinate from each conjugate pair, take the product of
discs of radii $R/\max_i|\sigma(Y_i)|$. Its volume is
\[
 \pi^{n/2}R^n\exp(-nh_\infty)
       =\pi^{n/2}2^n\sqrt{|\disc(F)|}/\Nrm\fa .
\]
The covolume of $\fa^{-1}$ is
$2^{-n/2}\sqrt{|\disc(F)|}/\Nrm\fa$. Minkowski's convex body theorem
gives \eqref{eq:rep}. No assumption on the ideal class of $\fa$ is needed.

\lead{The matrix}
Set $N=\lceil64\sqrt n\,R\rceil$. Take the first $n$ rows of $L$
to be $\tau(X)$ for all embeddings $\tau:F\hookrightarrow E$, one
row per embedding. Append
\[
             N(1,0),\qquad N(0,1),\qquad N(1,-1)
\]
and two zero rows. An automorphism of $E$ selects the row indexed
by its restriction to $F$. This keeps the number of rows independent
of the degree of the Galois closure over $F$.

Put $G=\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$
and $\eta=1/1024$. The three added nonzero rows contribute $N^2G$
to the Gram matrix. By \eqref{eq:rep} and $G\ge\Id$, for each
$\sigma:E\hookrightarrow\C$ we have
\begin{equation}\label{eq:matrix}
 N^2G\le\Xi_\sigma\le N^2G+(1+2nR^2)\Id
                         \le (1+\eta)N^2G .
\end{equation}
For all $\alpha\in\cA$ we have $\alpha G^{-1}\alpha^t=2/3$ and
$\det G=3$. Using the upper bound for the determinant and the lower
bound for the matrix in \eqref{eq:matrix} gives
\begin{equation}\label{eq:charge}
 S_v\le S_*:=\tfrac14\log(4/3)+\tfrac12\log(1+\eta)<0.073
                  \qquad(c_v>0).
\end{equation}
Also $N\le65\sqrt n\,R$, so
\begin{align}
 \tfrac12J+\log2
 &\le\log N+\tfrac14\log3+\tfrac12\log(1+\eta)+\log2\nonumber\\
 &\le h(P)+\tfrac12 D_F+\tfrac12\log n+7 .
 \label{eq:arch}
\end{align}

\lead{The integral}
First replace $d_v$ by $c_v$ in $\psi_v$. The two linear terms in
the minimum cross at $u=3/2$, with common value $c_v$. Restoring
$d_v=c_v-\epsilon_v$ lowers the integral by at most
$\epsilon_v\int_1^2du/u^2=\epsilon_v/2$. Thus
\begin{align*}
 \psi_v-w_v S_v
 &\ge c_v\left(\tfrac23\log(3/2)+\tfrac13-\tfrac23\log(4/3)
                        -\tfrac23 S_*\right)-\epsilon_v/2\\
 &\ge \tfrac9{25}c_v-\epsilon_v/2 .
\end{align*}
This includes the places where $c_v=0$. For the constants one can use
$\log(4/3)<0.29$ in \eqref{eq:charge} and
$\log(9/8)\ge1/8-1/128$ in the last estimate. Apply
Theorem~\ref{th:spectral} with the data just constructed. Since
$\delta_v\ge0$ and $\theta<0$, equations \eqref{eq:loss} and
\eqref{eq:arch} give
\[
 \tfrac9{25}C_*
 \le \tfrac12J+\log2+\tfrac12(D_F+\radf_F(T))
 \le h(P)+D_F+\tfrac12\radf_F(T)+\tfrac12\log n+7 .
\]
\end{proof}

\section{The cover and its ramification}\label{sec:cover}

Return to the notation of Section~\ref{sec:cm}, with $h>0$.
Order the terms as in Lemma~\ref{lem:cm}. Take the degree-six cover
$D$ and the change of coordinates of \cite[\S3]{Beal}. With
$\omega$ a primitive cube root of unity, choose
\begin{equation}\label{eq:cover}
 r^2=-B/C,\qquad U^3=\frac{1+r}{1-r},\qquad
 Y(z)=(1-z,\,\omega-\omega^2 z),\qquad Q=[Y(U)] .
\end{equation}
Set $F=K(\omega,r,U)$, so $F$ is totally imaginary and
$n=d_F\le12d_K$. As $ABC\ne0$, $r\ne0,\pm1$ and $U^3\ne1$.
The determinant of the projective change of coordinates is
$\omega-\omega^2\ne0$. The points $[Y(1)],[Y(\omega)],[Y(\omega^2)]$
are the directions $(0,1),(1,-1),(1,0)$, respectively. Thus $Q$
avoids $\cA$. We have
\begin{equation}\label{eq:hcover}
 h(Q)\le h(U)+\log2\le \tfrac16 H+\tfrac43\log2 .
\end{equation}
Indeed $2h(r)=h(B/C)\le H$ and $3h(U)\le h(r)+\log2$.
Both linear fractional transformations have integral coefficients
of modulus at most one at every embedding.

\begin{lemma}\label{lem:local}
At the finite places of $F$ one can choose data as in
Proposition~\ref{prop:three} for $Q$ such that $T$ lies over $\cS$ and
\begin{equation}\label{eq:C}
   C_*\ge\tfrac12 L_B-\tfrac32\log3 .
\end{equation}
\end{lemma}

\begin{proof}
For $v\mid\ell$ put
\[
 m_v=\frac{\log(M_v/|B|_v)}{\log\ell},\qquad
 c_v=\max\{0,m_v/2-\tfrac32\ind_{\ell=3}\}\log\ell .
\]
If $m_v=0$ any of the three rows works. Otherwise
$|A|_v=|C|_v=M_v$, $\ord_v(r)=m_v/2>0$ and $U$ is a unit. Hence
\[
 \sum_{\xi^3=1}\ord_v(U-\xi)=\ord_v(2)+m_v/2 .
\]
Choose $\xi$ maximizing the order of $U-\xi$. The other two
orders are each at most $\ord_v(1-\omega)=\tfrac12\ind_{\ell=3}$
by the ultrametric inequality. Set $\alpha_v$ equal to the row in
$\cA$ representing $[Y(\xi)]$.

For $z=U,\xi$, the minimum of the two orders in $Y(z)$ is between
zero and $\tfrac12\ind_{\ell=3}$, since the second coordinate minus
$\omega^2$ times the first is $\omega-\omega^2$. Now
\[
 \det(Y(\xi),Y(U))=(\omega-\omega^2)(U-\xi).
\]
After normalizing each row locally to have maximum norm one, the
order of this determinant is at least
$m_v/2-\tfrac32\ind_{\ell=3}$ and at least zero. Its negative log
absolute value is $\lambda_v(Q,\alpha_v)$. This proves the required
local inequality. Positive $c_v$ forces unequal orders among
$a,b,c$. Summing proves \eqref{eq:C}.
\end{proof}

\begin{lemma}\label{lem:tower}
For the extension $F/K$ in \eqref{eq:cover} and the set $T$ in
Lemma~\ref{lem:local},
\begin{equation}\label{eq:tower}
 D_F+\tfrac12\radf_F(T)
       \le D_K+\radf_K(\cS)+3\log2+2\log3 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\fP$ of $F$ lie over $\fq$ of $K$ above $\ell$. Write
$e_0=e(\fq/\ell)$, $e'=e(\fP/\fq)$, and $b'$ for the exponent
of the relative different at $\fP$. The successive local ramification
indices divide $2,2,3$, since the cubic extraction takes place after
adjoining $\omega$. Thus $e'\mid12$.

If $\fq\notin\cS$ and $\ell>3$, both $B/C$ and $A/C$ are units.
Adjoining $\omega$ and $r$ is unramified there. Since
$(1-r)(1+r)=A/C$, the two factors are units, so adjoining $U$
is also unramified. Here $b'=0$ and $\fP\notin T$.

In general the local different bound \cite[Ch.~III, \S6]{Serre} is
\[
 b'\le e'-1+e'e_0\,v_\ell(e'),
\]
where $v_\ell$ is the usual valuation of integers. For completeness,
over the maximal unramified intermediate local field use the
Eisenstein polynomial of a uniformizer of degree $e'$. At that
uniformizer the nonzero terms of its derivative have distinct
orders modulo $e'$. The order of the derivative is therefore at most
the order of its leading term, as asserted.

By transitivity of the different, the contribution of $\fP$ to
$D_F-D_K+\tfrac12\radf_F(T)$ is
\[
 n_{\fP}\frac{b'+\tfrac12\ind_{\fP\in T}}{e'e_0}\log\ell
        \le n_{\fP}\bigl(1/e_0+v_\ell(e')\bigr)\log\ell .
\]
For $\ell>3$ sum only over $\fq\in\cS$, using
$\sum_{\fP\mid\fq}n_{\fP}\log\ell/e_0=\log\Nrm\fq/d_K$.
For $\ell=2,3$ use $1/e_0\le1$ and respectively $v_2(e')\le2$,
$v_3(e')\le1$ over all places. This gives \eqref{eq:tower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:height}]
If $h=0$ the result is immediate. Otherwise apply
Proposition~\ref{prop:three} to $Q$ with the choices of
Lemma~\ref{lem:local}. From \eqref{eq:LB}, \eqref{eq:rad},
\eqref{eq:hcover}, \eqref{eq:C} and \eqref{eq:tower},
\begin{align*}
 \tfrac9{50}(H-2h-\log2)-\tfrac{27}{50}\log3
 &\le\tfrac9{25}C_*\\
 &\le\tfrac16H+\tfrac43\log2+D_K+3h+3\log2+2\log3\\
 &\hspace{2em}+\tfrac12\log(12d_K)+7 .
\end{align*}
The coefficient difference $9/50-1/6$ equals $1/75$. Rearrangement
gives
\[
  (m/75-3.36)h
   \le D_K+\tfrac12\log d_K+
      7+\tfrac12\log12+(\tfrac43+3.18)\log2+2.54\log3 .
\]
The constant on the right is less than $15$, using $\log2<0.7$,
$\log3<1.1$ and $\log12<2.5$. This proves \eqref{eq:mainheight}.
\end{proof}

\section{Abelian fields and the large primes}\label{sec:abelian}

\begin{lemma}\label{lem:lower}
Suppose $K/\Q$ is finite abelian and unramified at $3$.
Every nontrivial point $P$ of $x^m+y^m=z^m$ over $K$ satisfies
\[
                  h(P)\ge \tfrac14\log(3/2)>\tfrac1{10}.
\]
\end{lemma}
\begin{proof}
We recall the argument of \cite[\S2]{MZ}. Write $P=(x:y:1)$.
The same automorphism $\varphi$ induces arithmetic Frobenius at
every place above $3$, since these Frobenius elements are conjugate
and the Galois group is abelian. If $\varphi(x)=x^3$ and
$\varphi(y)=y^3$, applying $\varphi$ to the equation gives
\[
             1=x^{3m}+y^{3m}=1-3(xy)^m ,
\]
which is impossible. Choose $z_0\in\{x,y\}$ with
$\Delta=z_0^3-\varphi(z_0)\ne0$. For $v\mid3$ we have
\[
 |\Delta|_v\le \tfrac13
             \max(1,|z_0|_v)^3\max(1,|\varphi(z_0)|_v).
\]
For integral $z_0$ this is the Frobenius congruence with uniformizer
$3$. Otherwise apply it to $z_0^{-1}$ and clear the denominator.
At other finite places the factor $1/3$ can be replaced by $1$, and
at infinite places by $2$. The product formula gives
$0\le4h(z_0)+\log2-\log3$, and $h(z_0)\le h(P)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:abelian}]
An abelian number field is totally real or CM, since complex
conjugation is central. Divide \eqref{eq:mainheight} by $h(P)$
and apply Lemma~\ref{lem:lower}. For $\Q(\zeta_N)$ the cyclotomic
discriminant formula gives $D_K\le\log N$, while $d_K\le N$.
\end{proof}

In particular, for odd $m$ prime to $3$ with $m>11\,550+1125\log N$,
the Fermat curve of exponent $m$ has a nontrivial point over
$\Q(\zeta_N)$ if and only if $3\mid N$. Indeed, when $3\mid N$ the
point $(-\omega:-\omega^2:1)$ works. This makes the conductor
dependence in the asymptotic question of \cite[Theorem~1]{MZ} explicit.

\begin{corollary}\label{cor:large}
Theorem~\ref{th:main} holds for $p\ge\cutoff$.
\end{corollary}
\begin{proof}
A nontrivial point would give $p<11\,550+1125\log p$.
At $\cutoff$ the right side is smaller than the left, since
$\log(\cutoff)<11$. The gap increases thereafter.
\end{proof}

\section{The finite verification}\label{sec:small}

This section gives a short independent computation for the range
needed here. It uses Sweeney's criterion for the second case.
The earlier verification in \cite[Appendix F]{MZ} used Kolyvagin's
criteria \cite[Theorems 7 and 9]{K95} for this range.

\subsection{The criteria}

Let $p$ be an odd prime. Clear denominators and divide the coordinates
by the largest common power of $\lambda=1-\zeta_p$. At least two are
units at $(\lambda)$ by the equation. In Case~I all three are units
there. In Case~II exactly one is divisible by $\lambda$. This step
does not require the common ideal of the coordinates to be principal.

For $p=3$ a unit at $\lambda$ is congruent to $1$ or $-1$ modulo
$\lambda$. Its cube is therefore congruent to $1$ or $-1$ modulo
$\lambda^3$, since $(3)=(\lambda)^2$. A sum of three such signs
is $\pm1$ or $\pm3$, none divisible by $\lambda^3$. This excludes
Case~I. Case~II follows from the regular-prime descent
\cite[Theorem 2]{Conrad}, as $\Z[\zeta_3]$ is Euclidean.

For $p>3$, let
\[
 I_p=\{i:2\le i\le p-3,\ i\text{ even},\ p\mid\num(B_i)\},
 \qquad \frac{T}{e^T-1}=\sum_{i\ge0} B_i\frac{T^i}{i!}.
\]
The Kummer--Hilbert theorem gives both cases if $I_p$ is empty
\cite[pp.~503--504]{K01}. If $|I_p|\le\lfloor\sqrt p\rfloor-2$,
Case~I holds by \cite[Theorem 6]{K99}.

To test Case~II let $q=kp+1$ be prime, $H_q=(\F_q^\times)^p$ and
$t\in\F_q^\times$ have order $p$. Define $\nu(u)\in\F_p$ for
$u\in\F_q^\times$ by $t^{\nu(u)}=u^k$. For even $i$ with
$2\le i\le p-3$ set
\begin{equation}\label{eq:gamma}
 \gamma_i=-\sum_{a=1}^{p-1}a^{p-1-i}\nu(1-t^a)\ \in\F_p,\qquad
 B(q)=\{i:2\le i\le p-3,\ i\text{ even},\ \gamma_i\ne0\}.
\end{equation}

\begin{criterion}[Sweeney, {\cite[pp.~7--9, Theorem 2]{Sw}}]\label{crit:sw}
For $1\le r=|I_p|\le4$ put
$(b_1,b_2,b_3,b_4)=(2,16,72,288)$. If a single prime $q$ as above satisfies
\begin{equation}\label{eq:test}
 H_q\cap(1-H_q)=\varnothing,\qquad I_p\subseteq B(q),\qquad
                         |B(q)|\ge b_r ,
\end{equation}
then Case~II holds over $\Q(\zeta_p)$.
\end{criterion}

\noindent
Our $p,q$ are Sweeney's $\ell,p$. The first test is his condition
$q\in J(p)$, since division by the last coordinate reduces a
nontrivial solution in $\F_q$ to two elements of $H_q$ adding to
one. Equation~\eqref{eq:gamma} is the logarithmic form of his
equation (1.2.1). The thresholds above are his $h(r)$ at
$r=1,2,3,4$.

\subsection{Reproducible computation}

\begin{proposition}\label{prop:finite}
For $3\le p<\cutoff$ the tests above exclude every nontrivial point.
\end{proposition}
\begin{proof}
We give the complete search rule and bounds. The calculation uses
only integer arithmetic and finite fields. No precomputed list of
irregular pairs or auxiliary primes is needed.

\begin{enumerate}
\item Enumerate the odd primes $p<\cutoff$ by trial division. For each,
form over $\F_p$ the polynomial
\[
    V(T)=\sum_{j=0}^{p-3}T^j/(j+1)!
\]
and invert it modulo $T^{p-2}$. The even positive indices where the
coefficient of the inverse vanishes give exactly $I_p$, since the
coefficient is $B_i/i!$ and all relevant factorials are units.
For $p=3$ the list is empty and we use the separate argument above.
\item For each nonempty list check $p\ge37$ and $r\le4$.
Thus the first-case test applies. Choose the \emph{least} even
$k$ in $[2,164]$ for which $q=kp+1$ is prime and $q\equiv2\bmod3$.
Set $t=2^k\bmod q$ and check $t\ne1$ and $t^p=1$.
\item Find $g=s^p\bmod q$ of order $k$ by trying $s=2,3,\ldots$
and testing $g^{k/l}\ne1$ for all prime divisors $l$ of $k$.
List $H_q=\{g^j:0\le j<k\}$ and check $1-u\notin H_q$ for
each $u\in H_q$. This test is made for every chosen $q$.
\item Tabulate $t^j\mapsto j$ for $0\le j<p$, and look up
$(1-t^a)^k$ to find $v_a=\nu(1-t^a)$ for $1\le a<p$.
Check $\gamma_i\ne0$ by \eqref{eq:gamma} for every $i\in I_p$.
As a second evaluation of these entries verify in $\F_q$ that
\[
 t^{\gamma_i}
   =\left(\prod_{a=1}^{p-1}(1-t^a)^{[-a^{p-1-i}]_p}\right)^k\ne1 ,
\]
where $[\,\cdot\,]_p$ denotes the least nonnegative residue.
\item Starting with $u_a=v_a$, for $j=1,\ldots,(p-3)/2$ replace
each $u_a$ by $a^2u_a$ in $\F_p$. Then $-\sum_a u_a=\gamma_{p-1-2j}$.
Count the nonzero entries in this scan, stopping at $b_r$.
Check that this threshold is reached for each $p$.
\end{enumerate}

All tests passed. The table records the number of primes in each
class, the largest cofactor and the largest number of entries read
in the last step. The row $r=0$ includes $p=3$.
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
$r$ & Primes & $\max k$ & $b_r$ & Maximum entries read\\
\midrule
0 & 1971 & --- & --- & ---\\
1 & 974 & 164 & 2 & 2\\
2 & 254 & 82 & 16 & 17\\
3 & 43 & 86 & 72 & 73\\
4 & 2 & 10 & 288 & 288\\
\bottomrule
\end{tabular}
\end{center}
There are $3244$ odd primes, $1273$ irregular primes and $1619$
irregular pairs. The descending scans read $9686$ entries and found
$9684$ nonzero. The largest auxiliary prime was
$4\,534\,109=164\cdot27\,647+1$. For example $p=37$ gives
$I_p=\{32\}$, $q=149$, $t=16$, $H_q=\{1,44,105,148\}$ and
$(\gamma_{34},\gamma_{32})=(34,11)$. The computation used
Python 3.12 with \texttt{python-flint} 0.9.0 for the series inversions.

As a check, a second computation reconstructed $q,t$ without the
first computation's tables, tested
$\gcd(X^k-1,(1-X)^k-1)=1$ in $\F_q[X]$ and used
\eqref{eq:gamma} directly for the descending scan. The only zeros
encountered before the stopping thresholds were $(p,i)=(1217,1196)$
and $(6263,6240)$. Neither index belongs to $I_p$.
Criterion~\ref{crit:sw} completes the verification.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Corollary~\ref{cor:large} and Proposition~\ref{prop:finite}
cover all odd primes.
\end{proof}

\lead{Attribution and responsibility}
Chung Pang Mok proposed the problem. The human authors take full
responsibility for the paper, including the arguments, computations
and text prepared with OpenAI Codex.


\clearpage
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{6pt}

\bibitem{Conrad}
K.~Conrad, \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/fltreg.pdf}{\emph{Fermat's last theorem for regular primes}},
University of Connecticut, Theorem~2.

\bibitem{Hotta}
K.~Zen-U Hotta, \href{https://hexagonmath.org/2612.02415v1}{\emph{Beal's conjecture, Pillai's equation and the strong Fermat--Catalan conjecture}},
Hexagon 2612.02415v1 (2026).

\bibitem{K95}
V.~A.~Kolyvagin, \href{https://www.mathnet.ru/eng/tm1197}{Fermat equations over cyclotomic fields},
\emph{Trudy Mat. Inst. Steklov.} \textbf{208} (1995), 163--185.
English translation in \emph{Proc. Steklov Inst. Math.} \textbf{208} (1995), 146--165.

\bibitem{K99}
V.~A.~Kolyvagin,
\href{https://doi.org/10.1070/IM1999v063n05ABEH000262}{On the first case of Fermat's theorem for cyclotomic fields},
\emph{Izv. Math.} \textbf{63} (1999), 983--994.

\bibitem{K01}
V.~A.~Kolyvagin,
\href{https://doi.org/10.1070/IM2001v065n03ABEH000337}{Fermat's equation over the tower of cyclotomic fields},
\emph{Izv. Math.} \textbf{65} (2001), 503--541.

\bibitem{MZ}
C.~P.~Mok and H.~Zheng,
\href{https://hexagonmath.org/2612.02208v1}{\emph{Fermat's equation of exponent $p$ over $\Q(\zeta_p)$: Heights, auxiliary primes and descent}},
Hexagon 2612.02208v1 (2026).

\bibitem{Lean}
OpenAI, \href{\ghroot/lean/docs/385.md}{\emph{Beal's conjecture and powerful progressions}},
\texttt{openai/math}, family 385 (2026),
revision \href{\ghroot/lean/docs/385.md}{\texttt{d8a83e95f2784780115951f4e26343f0de305676}}.
See \src{Spectral}{\texttt{Spectral.lean}},
\src{SpectralBound/Inequality}{\texttt{SpectralBound/Inequality.lean}},
\src{Jets}{\texttt{Jets.lean}}, \src{Band}{\texttt{Band.lean}} and the
\href{\ghroot/lean/OAI/NumberTheory/Transcendence/Arith/Place/Defs.lean}{place normalizations}.

\bibitem{Beal}
OpenAI, \oaipaper{Beals-conjecture-and-primes-of-order-three}{Beal's conjecture and primes of order three},
preprint, 14 December 2026, \S\S3--4.

\bibitem{Progressions}
OpenAI, \oaipaper{The-Erdos-Mollin-Walsh-conjecture-and-gaps-in-powerful-progressions}{The Erd\H{o}s--Mollin--Walsh conjecture and gaps in powerful progressions},
preprint, 14 December 2026, \S\S2--3.

\bibitem{Rog}
G.~Roguski,
\href{https://doi.org/10.5281/zenodo.25251711}{\emph{The Strong Fermat equation via cyclic heights and two Jacobians}},
version 1.0.1, Zenodo (2026), \S2.

\bibitem{Serre}
J.-P.~Serre, \emph{Local Fields}, translated by M.~J.~Greenberg,
Graduate Texts in Mathematics \textbf{67}, Springer, 1979.

\bibitem{MIT}
A.~V.~Sutherland,
\href{https://math.mit.edu/~drew/beal/}{\emph{Beal's conjecture and Fermat's Last Theorem}},
verification report for family 385, MIT, 15 December 2026.
See the \href{https://math.mit.edu/~drew/beal/logs/replay-results.txt}{Lean}
and \href{https://math.mit.edu/~drew/beal/logs/l4l-results.txt}{lean4lean}
module replay logs for \texttt{OAI.NumberTheory.Beal.SpectralBound.Inequality}.

\bibitem{Sw}
O.~Sweeney,
\href{https://academicworks.cuny.edu/gc_etds/5414/}{\emph{On the Second Case of Fermat's Last Theorem over Cyclotomic Fields}},
Ph.D. dissertation, Graduate Center, City University of New York,
2023. Appendix~A is joint with V.~A.~Kolyvagin.

\end{thebibliography}
\end{document}